\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,microtype}
\usepackage[a4paper,textwidth=155mm,textheight=237mm,centering]{geometry}
\usepackage{xcolor}
\definecolor{linkink}{RGB}{31,66,98}
\usepackage[colorlinks,linkcolor=linkink,citecolor=linkink,urlcolor=linkink]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\F}{\mathrm F}
\newcommand{\eps}{\varepsilon}
\newcommand{\row}{\operatorname{row}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\conv}{\operatorname{conv}}
\undef{\norm}
\DeclarePairedDelimiterX{\norm}[1]
  {\lVert}{\rVert}{\ifblank{#1}{\,\cdot\,}{#1}}
\title{Simultaneous Euclidean Sign-Sequence and Koml\'os Bounds}
\author{Lawrence Hollom}
\thanks{\href{mailto:lawrence.hollom@epfl.ch}{lawrence.hollom@epfl.ch}. Institute of Mathematics, EPFL, CH-1015 Lausanne, Switzerland}
\date{}
\begin{document}
\begin{abstract}
Let \(v_1,\ldots,v_n\in\mathbb{R}^d\) be vectors with $\lVert v_i \rVert_2 \leq 1$ and let $\varepsilon_1,\dotsc,\varepsilon_n$ be independent and uniform random signs. The Komlós conjecture states that there is a constant $C$ such that the probability that $\bigl\lVert\sum_{i=1}^n \varepsilon_i v_i\bigr\rVert_\infty < C$ is positive, and has recently been proved. The optimal Euclidean sign-sequence bound, also recently proved, asserts that there is a constant $C$ such that, for all $k$, we have $\bigl\lVert\sum_{i=1}^k \varepsilon_i v_i\bigr\rVert_2 < C \sqrt{d}$ with positive probability.

We prove that there is a universal constant $c > 0$ such that, for all $C$ sufficiently large in terms of $c$, the probability that both of the above bounds are simultaneously satisfied by $\varepsilon_1,\dotsc,\varepsilon_n$ is at least $\exp(-cn/C^2)$, which is optimal up to the value of $c$.
\end{abstract}
\maketitle

\subsection*{Statement of AI use}
The remainder of this manuscript was generated autonomously by ChatGPT.
While we are sharing the results now, we intend to understand them thoroughly and produce a human-written paper, to eventually appear on arXiv.
A Lean formalisation of these results\footnote{There is no guarantee that the Lean proof aligns with those presented here.} can be found at \cite{lean}.

\section{Introduction}

Given an ordered list of vectors, choose a sign for each and trace the
successive partial sums. How close can the walk stay to the origin, and
how close can it finish? For vectors in the Euclidean unit ball of
\(\R^d\), an orthonormal basis forces the walk to reach Euclidean distance
\(\sqrt d\) under every signing. Yet for the standard basis every endpoint
has all its coordinates in \(\{-1,1\}\). This suggests measuring the
whole path in the Euclidean norm and asking for a finer, coordinatewise
bound at the endpoint.

Each bound is attainable on its own. The Koml\'os theorem gives a
signing whose endpoint lies in a cube of constant width \cite{gfl,kl}.
The Euclidean signed-series theorem gives a signing whose entire path
lies in a ball of radius \(O(\sqrt d)\) \cite[Theorem~1.1]{steinitz}.
These existence statements can select different signings. We show that
both bounds hold for the same signs and give a lower bound on the
fraction of the \(2^n\) signings that work.

\begin{theorem}[Simultaneous endpoint and path bounds]\label{thm:main}
There are absolute constants \(c_0,C>0\) with the following property.
Let \(d\ge1,\ n\ge0\), let \(v_1,\ldots,v_n\in\R^d\) satisfy \(\|v_i\|_2\le1\),
and let \(\eps_1,\ldots,\eps_n\) be independent uniform signs. Put
\[
   S_0=0,\qquad S_k=\sum_{i=1}^k\eps_i v_i,\qquad
   \tau=\sum_{i=1}^n\|v_i\|_2^2.
\]
For every \(R,L\ge c_0\),
\begin{equation}\label{eq:main}
 \Prob\!\left\{\|S_n\|_\infty\le R,\quad
            \max_{0\le k\le n}\|S_k\|_2\le L\sqrt d\right\}
 \ \ge\ \exp\!\left(-\frac{C\tau}{\min\{R,L\}^2}\right).
\end{equation}
\end{theorem}

Here \(\tau=\E\|S_n\|_2^2\). At a common scale \(R=L=t\), the theorem
gives at least \(2^n\exp(-C\tau/t^2)\) admissible signings. Even in
dimension one, confinement for the whole walk can have exponentially
small probability, as the example in Section~\ref{sec:excursions} shows.

The same bound holds for partial sums of independent symmetric random
vectors \(X_i\) in the Euclidean unit ball, with
\(\tau=\sum_i\E\|X_i\|_2^2\). Indeed, \((\eps_iX_i)_i\) has the same joint
law as \((X_i)_i\) for fresh independent uniform signs. Condition on the
vectors, apply \eqref{eq:main}, and use Jensen's inequality.

\subsection*{Balancing the endpoint}
The endpoint question includes the discrepancy problem of Beck and
Fiala \cite{beckfiala}. If each element of a set system belongs to at most
\(q\) sets, the columns of its incidence matrix have Euclidean norm at
most \(\sqrt q\). Dividing by \(\sqrt q\) turns them into unit-ball
vectors. A constant endpoint bound then gives a two-colouring whose
imbalance on every set is \(O(\sqrt q)\). The original integer-making
argument gives a bound linear in \(q\), with an exposition in
\cite[\S2.1]{bn}.
Banaszczyk's Gaussian vector balancing theorem \cite{banaszczyk} gave
an \(O(\sqrt{\log(2d)})\) endpoint bound, by taking a cube of Gaussian
measure at least one half. Bansal, Dadush and Garg gave an efficient
algorithm achieving the square-root logarithmic bound \cite{bdg}.

For square matrices, Bansal and Jiang subsequently improved the power of
the logarithm to one quarter, up to iterated logarithmic factors \cite{bj}.
Guo, Fang and Lu obtained the constant bound by studying how much a
probability density changes when translated in the direction of one
of the input vectors \cite{gfl}. This approach grew out of work of
Smirnov and Vershynin on keeping a walk in a convex body while discarding
some steps \cite{sv}. The elementary proof of Karingula and Lovett
\cite{kl} uses the overlap between translated copies of a density to
move its mean to a signed sum. We use a version of this argument in which the move at
each step depends on the preceding choices.

\subsection*{Balancing the path}
There are two ways to exercise control over a sequence of partial sums.
In the classical rearrangement problem of Steinitz \cite{steinitz1913},
one is given a zero-sum family and may permute the vectors. Grinberg
and Sevast'yanov proved that vectors in the unit ball of an arbitrary
\(d\)-dimensional normed space can be ordered so that all partial sums
lie in \(d\) times that ball \cite{gs}. In the signed-series problem the
order is prescribed and the signs are free. B\'ar\'any and Grinberg gave
the bound \(2d-1\) for this problem in an arbitrary norm \cite{bg}.
Chobanyan proved that a uniform bound for signed partial sums gives
the same bound for rearrangements of zero-sum families \cite{chobanyan}.
B\'ar\'any gives a short proof of this transference theorem
\cite[Theorem~7.1]{baranysurvey}. In Euclidean space
the \(O(\sqrt d)\) signed-prefix bound of \cite{steinitz} attains the
scale forced by the orthonormal-basis example above.

The choice of norm at intermediate times matters. Banaszczyk obtained
an \(O(\sqrt{\log(2dn)})\) bound on the maximum coordinate over all
prefixes \cite{series}. Bansal, Jiang, Meka, Singla and Sinha studied
how this bound changes under random perturbations of the input
\cite{prefix}. For prescribed inputs, Kintali constructed sequences
for which every signing has a prefix with a coordinate of magnitude
\(\Omega(\sqrt{\log d})\) \cite{kintali,hollom}. Thus a constant-width
cube at every time is impossible in general. Theorem~\ref{thm:main}
places this stronger coordinate constraint at the terminal time.

\subsection*{Counting simultaneous signings}
For the endpoint alone, Akbas and Sra proved that at least
\(2^n\exp(-C\tau/R^2)\) signings land in the cube
\cite[Corollary~4.1]{akbassra}. Theorem~\ref{thm:main} shows that at a
common scale \(R=L=t\) one can impose the Euclidean constraint on
every prefix and retain a lower bound of the same exponential order.
A separate probability estimate for each event would leave their
intersection undetermined.

The proof has two parts. Section~\ref{sec:excursions} stops the walk whenever
its displacement reaches a prescribed length. If one can sign the resulting
block displacements to satisfy both bounds, then each completed excursion
costs at most one binary choice. The expected number of excursions gives
the exponent in \eqref{eq:main}.

The signing itself is constructed in Section~\ref{sec:signing}.
A contracted walk turns the endpoint and prefix requirements into convex
constraints on a vector of real coefficients. A density supported on these
constraints has enough overlap with its coordinate translates to round its
mean, one coordinate at a time. The geometric work is to produce that
density. Sections~\ref{sec:geometry} and~\ref{sec:density} do so by following
the row spaces of the contracted walk and imposing a Gaussian cutoff for
each of a finite family of linear maps. Appendix~\ref{sec:cutoffs} proves
the estimate for these cutoffs. We use finite-dimensional linear algebra
and convex separation, elementary probability, and integration.
Throughout, \(\|\cdot\|\) denotes the Euclidean norm, and
\(\|x\|_\infty=\max_j|x_j|\).

\section{From one signing to a probability bound}\label{sec:excursions}

The deterministic statement must apply to every sequence, since it will
be used on the displacements of random blocks.

\begin{proposition}[Simultaneous signing]\label{prop:det}
There is an absolute \(K\ge1\) such that any ordered sequence
\(w_1,\ldots,w_b\) in the Euclidean unit ball of \(\R^d\) admits signs
\(\delta_1,\ldots,\delta_b\) satisfying
\[
 \left\|\sum_{j=1}^b\delta_jw_j\right\|_\infty\le K,\qquad
 \max_{0\le a\le b}\left\|\sum_{j=1}^a\delta_j w_j\right\|\le K\sqrt d .
\]
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:main} from Proposition~\ref{prop:det}]
The empty walk has probability one of satisfying both bounds. Assume
\(n\ge1\). Let \(t=\min\{R,L\}\) and \(h=t/[2(K+1)]\), and take \(c_0=2(K+1)\),
so \(h\ge1\). Starting at time zero, end a block the first time the walk
has moved a Euclidean distance at least \(h\) from the start of that block.
Restart at this endpoint and retain the final unfinished block if it is
nonempty. Every displacement from the start of a block to a point in
it has norm at most \(h+1\).

Write \(N\) for the number of completed blocks. We claim that
\begin{equation}\label{eq:crossings}
                      h^2\E N\le\tau .
\end{equation}
Keep a running sum of the squared norms of the completed block
displacements, and add the squared norm of the current displacement \(z\).
At step \(i\) the conditional expected increase, given the previous
signs, is
\[
   \tfrac12\|z+v_i\|^2+\tfrac12\|z-v_i\|^2-\|z\|^2=\|v_i\|^2.
\]
Closing a block transfers its squared displacement to the completed sum.
The final account therefore has expectation \(\tau\) and is at least
\(Nh^2\), proving \eqref{eq:crossings}.

Reversing all signs in any block preserves the block boundaries, since
it preserves every distance from that block's start. The sign words
therefore split into classes under these reversals. A class with \(b\)
nonempty blocks has size \(2^b\). Fix a word in the class and apply
Proposition~\ref{prop:det} to its \(b\) block displacements divided by
\(h+1\). The chosen reversals give a word with endpoint of maximum norm
at most \(K(h+1)\), and with norm at most \(K(h+1)\sqrt d\) at every block
boundary. Inside a block a further displacement of norm at most \(h+1\)
is added. Since \(h+1\le2h\) and \(d\ge1\), this word satisfies both bounds
in \eqref{eq:main}.

Reversing all \(b\) signs of this choice gives a second good word.
Thus the good fraction in the class is at least \(2^{1-b}\ge2^{-N}\),
because \(b\le N+1\). The sign words are equiprobable. Averaging over
classes, applying Jensen's inequality and then \eqref{eq:crossings}, we get
\[
 \Prob\{\text{both bounds hold}\}\ \ge\ \E 2^{-N}
 \ \ge\ 2^{-\E N}\ \ge\ \exp\big(-(\log 2)\tau/h^2\big).
 \qedhere
\]
\end{proof}

\begin{remark}
The scale of the exponent is already necessary in dimension one. Take
all \(v_i=1\) and \(R=L=t\ge1\). If the walk stays in \([-t,t]\), the
displacement on each block of \(m=\lceil16t^2\rceil\) steps is at most
\(2t\). For a sum \(Z\) of \(m\) fair signs, \(\E Z^2=m\) and
\(\E Z^4=3m^2-2m\). Cauchy--Schwarz gives
\(m\le m/2+(\E Z^4\,\Prob\{Z^2\ge m/2\})^{1/2}\), so a block has
displacement larger than \(2t\) in absolute value with probability at
least \(1/12\). Independence gives an upper bound
\((11/12)^{\lfloor n/m\rfloor}\), which is at most
\(\exp(-cn/t^2)\) for \(n\ge2m\) and an absolute \(c>0\).
\end{remark}

\section{The construction of a simultaneous signing}\label{sec:signing}

For a subspace \(E\subseteq\R^n\), let \(P_E\) be orthogonal projection
onto \(E\). Let \(e_1,\ldots,e_n\) be the standard basis. The translation
distance of a probability density \(p\) on \(\R^n\) is
\[
       \Delta(p,u)=\tfrac12\int_{\R^n}|p(x+u)-p(x)|\,dx .
\]
Thus \(1-\Delta(p,u)\) is the mass common to \(p\) and its translate.
The geometric input is the following version of the filtered path and slab
estimates of \cite[Proposition~2.2 and Lemma~2.3]{steinitz}.

\begin{lemma}\label{lem:body}
Suppose \(E_0=\{0\}\) and \(E_i\subseteq E_{i-1}+\R e_i\) for subspaces
\(E_i\subseteq\R^n\), \(1\le i\le n\). Let \(U\) be a real matrix
with \(n\) columns whose rows and columns all have Euclidean norm at most
one. There is an absolute \(A\ge1\) and an even, compactly supported
probability density \(p\) on \(\R^n\) such that
\(\Delta(p,5e_j)\le1/5\) for every \(j\). Every \(x\in\supp p\) satisfies
\[
           \|P_{E_i}x\|\le A\sqrt{\dim E_i}\quad(1\le i\le n),
           \qquad \|Ux\|_\infty\le A .
\]
\end{lemma}

Sections~\ref{sec:geometry} and~\ref{sec:density} prove the lemma. We
first explain why this particular density gives a signing. The next
lemma adapts the splitting and rounding argument of Karingula and
Lovett \cite[Lemma~1.4 and \S3]{kl} to offsets determined by earlier
coordinates, as in \cite[Proposition~2.1]{steinitz}. See also
\cite[\S2.2]{hollom} for an exposition of the splitting argument.

\begin{lemma}[Rounding with triangular offsets]\label{lem:round}
Let \(p\) be a compactly supported probability density on \(\R^n\)
with mean zero and \(\Delta(p,5e_j)\le1/5\) for all \(j\). Let \(M\) be
a strictly lower triangular \(n\times n\) matrix with
\(\|My\|_\infty\le1/4\) for every \(y\in\supp p\). Then some
\(x\in\conv(\supp p)\) satisfies \(x-Mx\in\{-1,1\}^n\).
\end{lemma}

\begin{proof}
Prepare one auxiliary bit for each coordinate in the order
\(n,n-1,\ldots,1\). If \(f(x,b)\) is the current density with existing
bit string \(b\), put \(u=(5/2)e_i\) and give the two new bit values
densities
\[
 \begin{aligned}
 f_0(x,b)&=\tfrac12\max\{f(x+u,b),f(x-u,b)\},\\
 f_1(x,b)&=\tfrac12\min\{f(x+u,b),f(x-u,b)\}.
 \end{aligned}
\]
Their sum is the average of the translates. Hence total mass, mean in
\(\R^n\), and the marginal distribution of the existing bits are preserved.
For labelled densities define \(\Delta\) by summing over the labels in
its defining integral. Sorting two real numbers in decreasing order is
nonexpansive for the \(\ell_1\) distance between pairs. Applying this
pointwise to the values of \(f\) and of a translate, then integrating,
shows that no translation distance increases. The new bit consequently
has probability \((1-\Delta(f,2u))/2\ge2/5\) of being \(1\).

Now remove the bits in order \(1,\ldots,n\). A point carrying bit \(0\)
has at least one parent \(x+u\) or \(x-u\) in the preceding density's
positive set, with the same remaining labels. Send it to such a parent,
choosing \(x+u\) whenever available. A point carrying bit \(1\) has both
parents available. Send a proportion \(\alpha\) of this mass to \(x+u\)
and the rest to \(x-u\). These operations keep all remaining labels,
so their probabilities persist, and each new density is carried by the
positive set of the corresponding earlier stage. As \(\alpha\) varies from
zero to one, the attainable changes of mean in coordinate \(i\) fill a
closed interval in \([-5/2,5/2]\) of length
\(5\Prob\{\text{bit }i=1\}\ge2\).

Let \(m\) be the mean just before bit \(i\) is removed. Its first \(i-1\)
coordinates already have their final values. At this stage every point's
first \(i-1\) coordinates agree with those of a point in \(\supp p\),
since the forward operations still in force concern only coordinates \(i,\ldots,n\).
Thus \(\ell=(Mm)_i\) lies in \([-1/4,1/4]\), by triangularity and
averaging. The two targets \(\ell-1,\ell+1\) divide \([-5/2,5/2]\) into
a middle gap of length two and two outer gaps of length at most \(7/4\).
Every closed subinterval of length at least two therefore meets a target.
Choose \(\alpha\) to make that change of mean. Before this step the
\(i\)th mean was zero, since earlier reversals moved only coordinates
smaller than \(i\). Later steps leave it fixed. The final distribution
is supported on \(\supp p\), and its mean \(x\) satisfies
\(x_i-(Mx)_i\in\{-1,1\}\) for every \(i\). Compactness puts this mean in
\(\conv(\supp p)\).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:det}]
We use the contracted walk of \cite{steinitz}. Write the given vectors as
\(v_1,\ldots,v_n\). Take
\(\sigma=1/(4A)\), where \(A\) is from Lemma~\ref{lem:body}, and set
\[
 b_i=\sigma v_i,\qquad C_i=I-b_i b_i^T .
\]
We contract the current sum in the direction \(b_i\) before adding the
next coefficient. The amount removed determines the offset in the
rounding lemma. Starting at \(R_0=0\), define \(R_i:\R^n\to\R^d\) and
the \(i\)th row of \(M\) by
\[
 R_i x=C_i R_{i-1}x+b_i x_i,\qquad (Mx)_i=b_i^T R_{i-1}x.
\]
Then \(M\) is strictly lower triangular, and
\begin{equation}\label{eq:increments}
              R_i x-R_{i-1}x=b_i\big(x_i-(Mx)_i\big).
\end{equation}
We verify the hypotheses of Lemma~\ref{lem:body} for the row spaces
\(E_i=\row(R_i)\) and for the matrix \(U\) formed by stacking
\(M/\sigma\) above \(R_n\).

The recurrence gives \(E_i\subseteq E_{i-1}+\R e_i\). Moreover
\[
 C_i^2+b_i b_i^T=I-(1-\|b_i\|^2)b_i b_i^T\preceq I,
\]
where \(\preceq\) is the positive semidefinite order. As \(R_{i-1}e_i=0\),
induction gives \(R_iR_i^T=C_iR_{i-1}R_{i-1}^TC_i+b_ib_i^T\preceq I\).
In particular, \(\|R_i x\|\le\|P_{E_i}x\|\), and every row of \(U\)
has norm at most one.

For the columns, fix \(j\) and put \(z_i=R_i e_j\). Then \(z_j=b_j\)
and \(z_i=C_i z_{i-1}\) for \(i>j\). The preceding matrix inequality yields
\[
 |M_{ij}|^2=(b_i^Tz_{i-1})^2\le\|z_{i-1}\|^2-\|z_i\|^2
 \qquad (i>j).
\]
Summing gives \(\|Me_j\|^2+\|R_n e_j\|^2\le\|b_j\|^2\le\sigma^2\).
Since \(\sigma\le1\), this implies \(\|Ue_j\|\le1\).

Lemma~\ref{lem:body} now gives an even density supported where
\[
   \|R_i x\|\le A\sqrt d\quad(1\le i\le n),\qquad
   \|R_nx\|_\infty\le A,\qquad \|Mx\|_\infty\le1/4.
\]
Here \(\dim E_i\le d\). These constraints are convex, so they hold for
the point \(x\) of Lemma~\ref{lem:round}. With
\(\eps_i=x_i-(Mx)_i\), summing \eqref{eq:increments} gives
\(R_i x=\sigma\sum_{j\le i}\eps_j v_j\). This proves both signing bounds
with \(K=A/\sigma\).
\end{proof}

\section{Controlling the successive row spaces}\label{sec:geometry}

It remains to construct the density in Lemma~\ref{lem:body}. A weight
\(q_j>0\) will specify the importance of translation in direction \(e_j\).
Write \(Q=\operatorname{diag}(q_1,\ldots,q_n)\) and
\(\|D\|_{\F}^2=\tr(D^TD)\) for the squared Frobenius norm of a real matrix.
For a single constraint \(\|Dx\|\le2\), the Gaussian cutoff of
Appendix~\ref{sec:cutoffs} incurs a weighted translation cost proportional
to \(\|D\|_{\F}^2\|DQ^{1/2}\|_{\F}^2\). We construct constraints that
control every row space at a total cost independent of the number of times
that space changes.

\begin{lemma}\label{lem:maps}
Let \(E_0=\{0\}\) and \(E_i\subseteq E_{i-1}+\R e_i\) be subspaces
of \(\R^n\), \(1\le i\le n\), and let \(Q\) be any positive diagonal
\(n\times n\) matrix. There are absolute constants \(B,C>0\) and a finite
family \(\mathcal D\) of real matrices with \(n\) columns such that
\begin{equation}\label{eq:budget}
 \|D\|_{\F}\le\tfrac14\quad(D\in\mathcal D),\qquad
 \sum_{D\in\mathcal D}\|D\|_{\F}^2\|DQ^{1/2}\|_{\F}^2\le C\tr Q .
\end{equation}
If \(x\in\R^n\) satisfies \(\|Dx\|\le2\) for every \(D\in\mathcal D\),
then \(\|P_{E_i}x\|\le B\sqrt{\dim E_i}\) for every \(i\).
\end{lemma}

\begin{proof}
\emph{Variation at a fixed scale.}
We first track the directions in \(E_i\) on which the compression of \(Q\)
has eigenvalues comparable to a chosen \(\theta>0\). Put
\[
 H=(I+Q/\theta)^{1/2},\qquad W=I-H^{-2},\qquad
 \Pi_i=P_{HE_i},\qquad B_i=\Pi_i W\Pi_i .
\]
The diagonal entries of \(W\) are \(a_j=q_j/(q_j+\theta)\).
We measure this compression in the original coordinates and keep track
of the squared norm added or discarded up to time \(i\). Set
\[
 F_i=H^{-1}B_iH^{-1},\qquad
 s_i=2\sum_{j\le i}a_j^2-\|B_i\|_{\F}^2.
\]
The scalar \(s_i\) measures how far \(F_i\) can move. In fact, for \(l<i\),
\begin{equation}\label{eq:variation}
                   \|(F_i-F_l)H\|_{\F}^2\le2(s_i-s_l).
\end{equation}
To see this, note that \(E_l\) is supported on the first \(l\)
coordinates. Iterating the subspace inclusion shows that \(HE_i\) is
contained in the orthogonal sum of \(HE_l\) and the axes \(e_{l+1},\ldots,e_i\).
The compression of \(W\) to this larger space is
\(\widehat B=B_l+\sum_{l<j\le i}a_j e_je_j^T\), since \(W\) is diagonal.
Compressing \(\widehat B\) to \(HE_i\) gives \(B_i\). In the Frobenius
inner product \(\langle Y,Z\rangle=\tr(Y^TZ)\), the map
\(Y\mapsto\Pi_iY\Pi_i\) is an orthogonal projection. Hence
\[
 \begin{aligned}
 \|(F_i-F_l)H\|_{\F}^2
 &\le\|B_i-B_l\|_{\F}^2\\
 &\le 2\big(\|\widehat B\|_{\F}^2-\|B_i\|_{\F}^2
                     +\|\widehat B-B_l\|_{\F}^2\big)=2(s_i-s_l).
 \end{aligned}
\]
Here \(\|H^{-1}\|\le1\) in operator norm. In particular, \(s_i\) is
nondecreasing and \(s_0=0\).

\smallskip
\emph{Summing over scales.}
Let \(V\) have orthonormal columns spanning \(E_i\), and put
\(A_i=V^TQV/\theta\). Define \(r(u)=u/(1+u)\) and
\(\phi(u)=u/(1+u)^2\). We have
\begin{equation}\label{eq:spectrum}
       F_i=V\phi(A_i)V^T,\qquad
       k_i:=\|F_iH\|_{\F}^2=\tr\big(r(A_i)\phi(A_i)\big).
\end{equation}
Indeed, \(\Pi_i=HV(V^TH^2V)^{-1}V^TH\), since \(HV\) spans \(HE_i\).
Now \(V^TH^2V=I+A_i\) and \(V^THWHV=A_i\), which yield the formula
for \(F_i\). Taking its squared norm after right multiplication by \(H\)
gives the second formula, since \((1+u)\phi(u)^2=r(u)\phi(u)\).
Both formulas have their zero interpretation if \(E_i=\{0\}\).

Take \(\theta\) through the powers of two in
\([\tfrac12\min_j q_j,\max_j q_j]\). Superscripts will indicate the
scale when we sum over it. The two bounds we need are
\begin{equation}\label{eq:scales}
 \sum_\theta k_i^\theta\le\dim E_i,\qquad
 \sum_\theta\theta(1+s_n^\theta)\le6\tr Q .
\end{equation}
Indeed, for \(u>0\) the difference
\[
    r(u)-r(u/2)=\frac{u}{(1+u)(2+u)}
\]
dominates both \(r(u)\phi(u)\) and \(\phi(u)/2\). For any \(\lambda>0\)
these differences at \(u=\lambda/\theta\) telescope to one over all
dyadic scales. Applying the first comparison to the eigenvalues of
\(V^T QV\) proves the first inequality. For the second, discard the
negative term in \(s_n\) and use
\(\theta a_j^2=q_j\phi(q_j/\theta)\). The second comparison gives
\(\sum_\theta\theta s_n^\theta\le4\tr Q\), and the retained scales
satisfy \(\sum_\theta\theta\le2\max_j q_j\).

\smallskip
\emph{A family of constraints of bounded cost.}
Fix a scale again. Group the indices \(i\) by the integer
\(\lfloor2s_i\rfloor\). Within each group put
\[
 t_i=2s_i-\lfloor2s_i\rfloor,\qquad
 T_i=F_i/\max\{1,\sqrt{k_i}\}.
\]
Then \(T_iH\) is the nearest point to \(F_iH\) in the Frobenius unit
ball. Projection onto a Euclidean ball is nonexpansive, so
\eqref{eq:variation} yields
\[
       \|T_iH\|_{\F}\le1,\qquad
       \|(T_i-T_l)H\|_{\F}^2\le|t_i-t_l|
       \quad\text{within each group.}
\]
At scale \(\theta\) there are at most \(1+2s_n^\theta\) groups, hence
the sum of \(\theta\) over all groups and scales is at most \(12\tr Q\)
by \eqref{eq:scales}.

To impose the constraint for all \(T_i\) in one group, bisect \([0,1)\)
successively. Choose a representative \(T_i\) in each occupied
half-open interval. At level zero take the root map as \(J\). At each
level \(\ell\ge1\), let \(J\) be the difference between a representative
and its parent's representative. Stop upon separating the finitely many
distinct \(t_i\). Equal parameters have equal maps, so each \(T_i\)
is the sum of the increments along its chain. There are at most
\(2^\ell\) increments at level \(\ell\), and
\(\|JH\|_{\F}^2\le2^{1-\ell}\), by the length of the parent interval
and the unit bound at the root.

For each such \(J\), put \(D=2^{\ell/8}J/8\) in \(\mathcal D\).
Since \(\|DH\|_{\F}^2=\|D\|_{\F}^2+\theta^{-1}\|DQ^{1/2}\|_{\F}^2\),
each term on the right is at most \(2^{-3\ell/4}/32\). In particular,
\(\|D\|_{\F}\le1/4\). The total cost at level \(\ell\) of a group is
at most \(\theta\,2^\ell(2^{-3\ell/4}/32)^2\). Summing the geometric
series and then summing over groups proves \eqref{eq:budget}.
Conversely, if all the constraints \(\|Dx\|\le2\) hold, summing the
increments along a chain gives, at every scale,
\[
                \|T_i x\|\le16\sum_{\ell\ge0}2^{-\ell/8}=:B_0.
\]

\smallskip
\emph{Recovering the original projections.}
For a fixed \(i\) with \(E_i\ne\{0\}\), assign each eigenvalue \(\lambda\)
of \(V^TQV\) its unique dyadic scale \(\theta\le\lambda<2\theta\).
All these scales were retained since \(\min_jq_j\le\lambda\le\max_j q_j\).
On the associated eigenspace, \(F_i^\theta\) acts with eigenvalue
\(\phi(\lambda/\theta)\ge2/9\), by \eqref{eq:spectrum}. Write
\(\Theta_i\) for the set of assigned scales. Orthogonality of the
eigenspaces and \eqref{eq:scales} now give
\[
 \begin{aligned}
 \|P_{E_i}x\|^2
 &\le (9/2)^2\sum_{\theta\in\Theta_i}\|F_i^\theta x\|^2\\
 &\le (9B_0/2)^2\sum_{\theta\in\Theta_i}\max\{1,k_i^\theta\}
 \le 2(9B_0/2)^2\dim E_i .
 \end{aligned}
\]
The last inequality uses \(|\Theta_i|\le\dim E_i\). When \(E_i=\{0\}\)
the required bound holds directly.
\end{proof}

\section{One density for all coordinate translations}\label{sec:density}

\begin{proof}[Proof of Lemma~\ref{lem:body}]
First fix a positive diagonal matrix \(Q=\operatorname{diag}(q_1,\ldots,q_n)\).
To the family in Lemma~\ref{lem:maps} add the rows of \(U/8\) and \(I/8\)
as one-row matrices. The new maps have Frobenius norm at most \(1/8\).
Their total contribution to the sum in \eqref{eq:budget} is at most
\(2\tr Q\), since
\[
             \tr(UQU^T)=\sum_j q_j\|Ue_j\|^2\le\tr Q .
\]
The constraints for these additional maps imply
\(\|Ux\|_\infty,\|x\|_\infty\le16\).

Apply Lemma~\ref{lem:cutoffs} of Appendix~\ref{sec:cutoffs} to the enlarged
family. It gives an even density \(p\) supported where \(\|Dx\|\le2\)
for every map. By Lemma~\ref{lem:maps}, its support lies in the compact
convex set
\[
 \mathcal K=\{x:\ \|P_{E_i}x\|\le B\sqrt{\dim E_i}\ (1\le i\le n),
                  \ \|Ux\|_\infty\le16,\ \|x\|_\infty\le16\}.
\]
The set \(\mathcal K\) is independent of \(Q\). Summing the
cutoff estimate \eqref{eq:cutoffbound} at \(u=h e_j\) with weights \(q_j\)
and using \eqref{eq:budget} gives an absolute \(C_1\) such that
\begin{equation}\label{eq:weighted}
          \sum_{j=1}^n q_j\Delta(p,2he_j)^2\le C_1 h^2\tr Q .
\end{equation}

Now fix arbitrary weights \(w_j\ge0\) of sum one and set \(q_j=w_j+1/n\).
Then \(\tr Q=2\). Choose an absolute \(0<h\le1\) with
\(\sqrt{2C_1}h\le1/10\), and dilate the law of \(p\) by \(a=5/(2h)\).
For the resulting density \(\widetilde p\),
\(\Delta(\widetilde p,5e_j)=\Delta(p,2he_j)\).
By Cauchy--Schwarz and \eqref{eq:weighted},
\[
       \sum_{j=1}^n w_j\Delta(\widetilde p,5e_j)\le1/10.
\]
Every such density is even and supported on the same set \(a\mathcal K\).

To obtain one density for every coordinate, associate to each of these
densities the vector of its \(n\) translation distances. Let \(H\) be the
closure of the convex hull of these vectors plus the nonnegative orthant.
If \(y=(1/10,\ldots,1/10)\) lay outside \(H\), strict separation would
give a linear functional \(w\) with \(w\cdot y<\inf_{z\in H}w\cdot z\).
Upward closure forces \(w_j\ge0\), so we may normalize \(\sum_jw_j=1\).
The preceding weighted bound contradicts strict separation. Thus \(y\in H\).
Approximating \(y\) within \(1/10\) in maximum norm and discarding the
nonnegative summand gives a finite convex combination of distance vectors
whose coordinates are all at most \(1/5\). Translation distance is convex
in the density. The corresponding mixture therefore has the required
distances and is supported in \(a\mathcal K\). This proves the lemma
with \(A=\max\{1,aB,16a\}\).
\end{proof}

\appendix
\section{Gaussian cutoffs and translation distance}\label{sec:cutoffs}

We use a cutoff that varies only where \(\|Dx\|>1\). For a standard
Gaussian \(G\), the identity \(\E\|DG\|^2=\|D\|_{\F}^2\) controls the
mass there. A nonnegative function is log-concave if its positive set
is convex and its logarithm is concave there.

\begin{lemma}\label{lem:cutoffs}
Let \(\mathcal D\) be a finite family of real matrices with \(n\)
columns, each with Frobenius norm at most \(1/4\). There is an even
probability density \(p\) on \(\R^n\), supported where
\(\|Dx\|\le2\) for every \(D\in\mathcal D\), such that for all
\(u\in\R^n\),
\begin{equation}\label{eq:cutoffbound}
  \Delta(p,2u)^2
    \le C\left(\|u\|^2+
          \sum_{D\in\mathcal D}\|Du\|^2\|D\|_{\F}^2\right).
\end{equation}
Here \(C\) is absolute and \(\Delta(p,v)=\frac12\int_{\R^n}
|p(x+v)-p(x)|\,dx\).
\end{lemma}

\begin{proof}
In each Euclidean output space use the radial function
\[
 \eta(z)=\big[1-(\|z\|-1)_+^3\big]_+^3,\qquad t_+=\max(t,0).
\]
It equals one on the unit ball and vanishes outside the ball of radius
two. It is log-concave because \(1-(\|z\|-1)_+^3\) is concave on its
convex positive set. Both the gradient and the operator norm of the
Hessian of \(\eta\) are bounded by absolute constants. Indeed, on
\(1\le r\le2\) the radial profile has bounded first two derivatives,
and it joins the constant pieces with both derivatives zero.
For \(\|w\|\le1/4\) it follows that
\begin{equation}\label{eq:radialdefect}
 0\le\eta(z)^2-\eta(z+w)\eta(z-w)
 \le C\|w\|^2\mathbf{1}_{\{\|z\|>1/2\}} .
\end{equation}
The lower bound is log-concavity at the midpoint. For the upper
bound, \(t\mapsto\eta(z+tw)\eta(z-tw)\) is even and its second
derivative is bounded in absolute value by \(C\|w\|^2\). All three
factors in \eqref{eq:radialdefect} equal one when \(\|z\|\le1/2\).

Write \(\gamma\) for the standard Gaussian density on \(\R^n\) and set
\[
               p(x)=Z^{-1}\gamma(x)\prod_{D\in\mathcal D}\eta(Dx)^2,
\]
where the normalizing constant \(Z\) is positive since all cutoff factors
equal one near the origin. Let \(p_{-D}\)
be the normalized density obtained by deleting the factor indexed by
\(D\). We use the Gaussian moment comparison
\begin{equation}\label{eq:gaussiantilt}
        \E\|AX\|^2\le\|A\|_{\F}^2
 \quad\text{if \(X\) has density proportional to \(\gamma V\),}
\end{equation}
where \(V\) is bounded, nonnegative, continuous, even, log-concave
and positive near zero. Its proof is given below. Each \(p_{-D}\)
has this form. Therefore Markov's inequality gives
\[
 \E_{-D}\eta(DX)^2\ge1-\|D\|_{\F}^2\ge\tfrac12,\qquad
 \Prob_{-D}\{\|DX\|>1/2\}\le4\|D\|_{\F}^2 .
\]

It suffices to consider \(\|u\|\le1\), since translation distance is
at most one. Put \(a(u)=\int\sqrt{p(x+u)p(x-u)}\,dx\). The Gaussian
factor contributes \(e^{-\|u\|^2/2}\gamma(x)\) to the unnormalized
integrand. For the remaining factors put
\(A_D=\eta(Dx)^2\) and \(B_D=\eta(Dx+Du)\eta(Dx-Du)\).
Since \(0\le B_D\le A_D\), telescoping the product gives
\[
    \prod_D A_D-\prod_D B_D
       \le \sum_D (A_D-B_D)\prod_{E\ne D} A_E .
\]
Upon integration against \(\gamma/Z\), each summand becomes
\(\E_{-D}(A_D-B_D)/\E_{-D}A_D\).
The estimates above and \eqref{eq:radialdefect} bound it by
\(C\|Du\|^2\|D\|_{\F}^2\), since \(\|Du\|\le1/4\).
As \(1-e^{-\|u\|^2/2}\le\|u\|^2/2\), we obtain
\[
                  1-a(u)\le \tfrac12\|u\|^2+
                      C\sum_D\|Du\|^2\|D\|_{\F}^2 .
\]
Factoring the difference of the two translated densities as a
difference of squares and applying Cauchy--Schwarz yields
\(\Delta(p,2u)^2\le(1-a(u))(1+a(u))\le2(1-a(u))\).
This proves \eqref{eq:cutoffbound}.
\end{proof}

\begin{proof}[Proof of the moment comparison \eqref{eq:gaussiantilt}]
For a unit vector \(e\), the density of \(\langle e,X\rangle\) is
proportional to \(e^{-s^2/2}v(s)\), where
\[
            v(s)=\int_{e^\perp}e^{-\|y\|^2/2}V(se+y)\,dy .
\]
This function is even. Pr\'ekopa's marginal theorem \cite[Theorem~6]{prekopa}
gives log-concavity of \(v\), so \(v\) decreases on \([0,\infty)\).
Thus weighting a standard real Gaussian \(g\) by \(v(g)\) decreases
its second moment. Indeed, the increments of \(s^2\) and \(v(s)\)
between two independent copies of \(|g|\) have opposite signs, so
\(\E[g^2v(g)]\le\E[g^2]\E[v(g)]\). Summing over the rows of \(A\)
gives \eqref{eq:gaussiantilt}.

For completeness, the marginal theorem in this setting follows by
integrating out one coordinate at a time. Let \(a,b,c\) be the
one-dimensional slices of a log-concave integrand at two points and
their midpoint. They satisfy \(c((x+y)/2)\ge\sqrt{a(x)b(y)}\).
We claim that \(\int c\ge\sqrt{\int a\int b}\). For positive slice
integrals, normalize \(a,b\) to mass one and divide \(c\) by the
geometric mean of their original masses. The increasing map \(T\)
matching their cumulative distributions has
\(b(T(x))T'(x)=a(x)\) in the interior of the positive interval of
\(a\). Under the change of variable \(s=(x+T(x))/2\) we have
\[
  c(s)\,\frac{1+T'(x)}2
       \ge\sqrt{a(x)b(T(x))T'(x)}=a(x).
\]
Integration proves the claim. A zero slice integral gives the claim
immediately. The resulting marginal is midpoint log-concave, and
continuity gives log-concavity. In the present application all
successive marginals are continuous by Gaussian domination.
\end{proof}

\end{document}